\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\N}{\mathbb{N}}
\newcommand{\wt}{w^{*}}
\title{A 22-color automatic coloring avoids double triples, and a binary automatic coloring avoids double quadruples}
\author{Ian D'Ambrosio\\Nth Research Collective}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Brown, Jungi\'c and Poelstra asked in 2013 whether every finite coloring of
the positive integers contains a monochromatic double three-term arithmetic
progression. We give a $68$-automatic coloring with $22$ colors that avoids
these progressions. A partition lemma turns one additive-square-free word
into a coloring that controls the occurrence ranks in every color class.
The input is an auxiliary word of Chunqing Liu and Chuyu Liu. We also give
a two-state $9$-automatic binary word that avoids monochromatic double
four-term arithmetic progressions. This proves the binary clause of Brown,
Jungi\'c and Poelstra's Conjecture~2. Lean checks both infinite constructions,
including their automaticity.
\end{abstract}

\section{Definitions and main result}\label{sec:main}

Let $\N=\{0,1,2,\ldots\}$. For a coloring $c$ of $\N$ and a color $b$, set
$R_b(x)=\#\{j<x:c(j)=b\}$. If $c(x)=b$, this is the index of $x$ in the
increasing list of positions of color $b$, starting at index zero.
The points $x,x+d,\ldots,x+(k-1)d$ with $d>0$ form a \emph{monochromatic
double $k$-term arithmetic progression} if they have one color $b$ and
their $R_b$ values form an arithmetic progression. These ranks are strictly
increasing because each selected position of color $b$ counts at the next.
Adding one to the positions and ranks gives the convention of
Brown, Jungi\'c and Poelstra~\cite{BJP}. On a finite interval the ranks count
from its left endpoint. Let $\wt(r,k)$ be the least length that forces
such a progression in every coloring with $r$ available colors, or $\infty$
if there is no such length.

For example, if the even positions are red, the red positions $2,4,6,8$
have ranks $1,2,3,4$. They form a double quadruple. But in the red
class $\{0,1,2,4\}$, the points $0,2,4$ have ranks $0,2,3$. They form
an arithmetic progression of positions but not a double triple.

A coloring is $b$-automatic if a deterministic finite automaton with output
computes it from the base-$b$ digits of an index, most significant first.
Our automata start at a state fixed by digit zero, so either the empty
representation or a digit zero represents index zero.

\begin{theorem}\label{thm:main}
There is an explicit $68$-automatic $22$-coloring of $\N$ with no
monochromatic double triple. Each color occurs in every aligned block of
$352$ positions. There is an explicit two-state $9$-automatic binary coloring
of $\N$ with no monochromatic double quadruple.
\end{theorem}

The Lean statement is \texttt{Solution.answer : Challenge.frozen}.
The reference \texttt{Challenge.frozen} specifies the rank predicate, digit
order, state types, and block support without importing the solution.
Section~\ref{sec:verification} gives the correspondence with the proof.

Each finite prefix keeps the same ranks. Thus $\wt(22,3)=\infty$ and
$\wt(2,4)=\infty$. The first equality answers Problem~2 of~\cite{BJP}.
The second proves the binary clause of Conjecture~2. We make no claim
about $\wt(3,3)$ or $\wt(4,3)$, the other clauses in the journal version.
The authors proved $\wt(2,3)=17$ and gave a binary quadruple-free example
of length $30829$.
Theorem~4 in the journal prints the arguments of $w^*$ in reverse order.
Its example and Conjecture~2 specify the binary quadruple question.

Both proofs use the same reduction. Prefix counts taken modulo a small
integer force a common offset within the blocks. The full count identity
then gives a forbidden progression at a smaller scale. For triples,
Lemma~\ref{lem:partition} first reduces the problem to an additive-square-free
word. Section~\ref{sec:seed} gives that word and the address groups for 22 colors.
Section~\ref{sec:binary} gives the separate binary construction.

\paragraph{Pseudocode for evaluating the colorings.}
Use the digits of the input index $x$ from most significant to least
significant. Use the empty digit list at $x=0$.
\begin{center}
\fbox{\begin{minipage}{0.91\linewidth}\small
\textbf{22 colors, base 68}\\
Set $(a,r)\gets(30,0)$. \hfill \S\ref{sec:address}\\
For each digit $e$, set $(q,r')\gets\operatorname{divmod}(68r+e,352)$.
\hfill \S\ref{sec:address}\\
\hspace*{1em}Set $(a,r)\gets(\sigma(a)_q,r')$. \hfill \S\ref{sec:seedword}\\
Find the unique group $B_p$ containing $r$. \hfill \S\ref{sec:address}\\
Count the members $\ell$ of $B_p$ less than $r$. \hfill \S\ref{sec:partition}\\
Return $(p,1)$ if $\ell\le a$, else $(p,0)$. \hfill \S\ref{sec:partition}\\[2pt]
\textbf{Two colors, base 9}\\
Set $a\gets0$. \hfill \S\ref{sec:binmachine}\\
For each digit $e$, set $a\gets\mu(a)_e$. \hfill \S\ref{sec:binmachine}\\
Return $a$. \hfill \S\ref{sec:binmachine}
\end{minipage}}
\end{center}
Here $\operatorname{divmod}$ returns the quotient and the remainder, in that order.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Parameter & Meaning and value & Definition\\
\midrule
$x,e$ & input index and current digit & \S\ref{sec:main}\\
$a$ & seed letter $0$ through $30$, or binary state & \S\ref{sec:seedword}, \S\ref{sec:binmachine}\\
$M,r$ & block length $352$, address $0$ through $351$ & \S\ref{sec:address}\\
$q,r'$ & quotient digit and new address & \S\ref{sec:address}\\
$\sigma,\mu$ & substitutions of lengths $68$ and $9$ & \S\ref{sec:seedword}, \S\ref{sec:binmachine}\\
$p,\ell$ & group number $0$ to $10$, index $0$ to $31$ & \S\ref{sec:partition}, \S\ref{sec:address}\\
\bottomrule
\end{tabular}
\end{center}

\section{From one word to a partition}\label{sec:partition}

An \emph{additive $s$-power} consists of $s$ consecutive blocks of the same
positive length and the same sum. For an integer word $(a_i)_{i\ge0}$, write
$P(n)=\sum_{i<n}a_i$. The sums of consecutive blocks are differences of
successive values of $P$. Thus an additive $s$-power occurs exactly when
$P$ takes arithmetic-progression values on an $(s+1)$-term progression
of indices with positive step. Repeated values of $P$ are allowed.

\begin{lemma}[Partition lemma]\label{lem:partition}
Let $k\ge3$. Suppose a word $(a_i)_{i\ge0}$ with $0\le a_i\le D$
avoids additive $(k-1)$-powers. Partition the addresses $0,\ldots,M-1$
into $s$ sets $B_p$ of sizes $L_p\ge D+2$. Suppose that for each $p$,
\begin{equation}\label{eq:address}
 r,u,t\in B_p,\quad r+t\equiv 2u\pmod M\quad\Longrightarrow\quad r=u=t .
\end{equation}
Then a $2s$-coloring of $\N$ avoids monochromatic double $k$-term progressions,
with every color present in each aligned block of length $M$.
\end{lemma}

\begin{proof}
Write a position as $Mi+r$ with $0\le r<M$. Let $r$ have index $\ell$ in
the increasing list of $B_p$, starting at zero. Use color $(p,1)$ when
$\ell\le a_i$ and $(p,0)$ otherwise. Block $i$ contains $1+a_i$ points
of the first color and $L_p-1-a_i$ of the second. Both counts are positive.
At a position of the specified color the ranks are
\begin{align}
 R_{(p,1)}(Mi+r)&=i+P(i)+\ell,\label{eq:left}\\
 R_{(p,0)}(Mi+r)&=(L_p-1)i+\ell-1-P(i+1).\label{eq:right}
\end{align}
For color $(p,1)$, the count from the first $i$ blocks is $i+P(i)$
and the local count is $\ell$. For color $(p,0)$, the two counts are
$(L_p-1)i-P(i)$ and $\ell-1-a_i$. Their sum gives~\eqref{eq:right}.

In a monochromatic progression, every address lies in the same $B_p$.
Equation~\eqref{eq:address} applied to consecutive triples forces one
common address, and therefore one common $\ell$. If the position step
is $d$, the block indices then have positive step $d/M$. If the ranks
also formed a progression, subtracting the affine terms of~\eqref{eq:left}
would give equal steps of $P$ at the block indices. For~\eqref{eq:right},
the same argument gives equal steps of $P$ at the block indices plus one.
Either case gives a forbidden additive $(k-1)$-power.
\end{proof}

Address groups as in Lemma~\ref{lem:partition} always exist. Choose $M=4^q$
with $2^q\ge D+2$. Write each base-four digit as $2v+w$ with $v,w\in\{0,1\}$.
Group the addresses by their vector of $v$ values. In one group, the
low-digit congruence in~\eqref{eq:address} gives $w_0-2w_1+w_2\equiv0\pmod4$.
The left side is between $-2$ and $2$, so it equals zero. The three bits
then agree. Remove that digit, divide the congruence by four, and repeat.
Each of the $2^q$ groups contains $2^q$ addresses.

\subsection{Relation to covers}\label{sec:covers}

The partition lemma gives the reverse of the implication in
\cite[Proposition~1]{BJP} for triples, by contraposition. Their Theorem~5
and Remark~1 distinguish covers from partitions. The proof with covers
uses overlapping translates. Deleting overlaps does not preserve ranks.
For instance, $\{0,1,3,6\}$ avoids double triples. Deleting 1 makes
$0,3,6$ a double triple, as their ranks change from $(0,2,3)$ to $(0,1,2)$.

\begin{theorem}\label{thm:equivalence}
For each $k\ge3$, the following existence statements are equivalent:
\begin{enumerate}
\item An infinite bounded integer word avoids additive $(k-1)$-powers.
\item An increasing infinite sequence with bounded successive gaps avoids
double $k$-term progressions in its own enumeration.
\item A finite cover of $\N$ has every member free of double $k$-term
progressions in its own enumeration.
\item A finite partition of $\N$ has the same property, with every class
infinite and with bounded successive gaps.
\item A finite coloring of $\N$ avoids monochromatic double $k$-term progressions.
\end{enumerate}
\end{theorem}

\begin{proof}
Adding a constant to every letter preserves equality of sums of equal-length
blocks. To obtain (2) from (1), shift the letters to be positive and take
prefix sums. The converse takes the successive gaps. For (1) to (4),
shift the least letter to zero, then use Lemma~\ref{lem:partition} with the
base-four groups. Every class meets each aligned block, so its successive
gaps are bounded. Statement (4) gives (3) and (5), and (5) gives (3).

For (3) to (2), let $s$ be the smallest number of members in an avoiding
cover. Some length $L$ admits no interval cover by $s-1$ avoiding sets.
If $s=1$, take $L=1$. Otherwise, if no such $L$ exists, translate arbitrarily
long witnesses to start at zero. A cover of an interval gives a word over
the finite alphabet of nonempty membership sets. Restricting one member to
an interval subtracts a constant from all its ranks and preserves avoidance.
Thus the prefixes of the witnesses form a finitely branching tree of unbounded
depth. An infinite branch gives an avoiding cover with at most $s-1$ members.
Any violating progression on the branch would already occur in a prefix.
This contradicts the choice of $s$.

In a cover with $s$ members, every interval of length $L$ meets each member.
Otherwise, the other $s-1$ members restrict to an avoiding cover of that
interval. Each member is therefore infinite with bounded successive gaps.
\end{proof}

\section{The explicit 22-coloring}\label{sec:seed}
\subsection{The seed word}\label{sec:seedword}

Recent constructions give infinite additive-square-free words~\cite{Shallit,Liu}.
We use the base-68 auxiliary construction of Chunqing Liu and Chuyu Liu,
not the final coding to four integers. The arrays $G,T$ and the prefix
construction below come from Section~2.1 and Appendices~A.1 and D.1
of~\cite{Liu}. We use all inputs $0$ through $30$ and verify the required
properties over that full range. Read the table across rows from index zero.

\begin{center}
\footnotesize\ttfamily
\begin{tabular}{@{}rl@{}}
\toprule
$G$ & 0 0 11 11 12 12 20 20 21 21 26 26 27 27 29 29 30 30\\
& 38 38 39 39 41 41 42 42 53 53 54 54 62 62 63 63 77 77\\
& 78 78 89 89 90 90 104 104 105 105 107 107 108 108 122 122 123 123\\
& 128 128 129 129 131 131 132 132 143 143 144 144 149 149 150\\ \midrule
$T$ & 0 2 2 4 5 7 8 10 11 13 14 16 17 19 20 22 23 25\\
& 26 28 29 31 32 34 35 37 38 40 41 43 44 46 47 49 50 52\\
& 53 55 56 58 59 61 62 64 65 67 68 70 71 73 74 76 77 79\\
& 80 82 83 85 86 88 89 90 90 90 90 90 90 90 90\\ \bottomrule
\end{tabular}
\end{center}

For a letter $a\in\{0,\ldots,30\}$ and $0\le r\le68$, set
$H_a(r)=G_r+15\min(T_r,3a)$. The substitution $\sigma$ has the child
$\sigma(a)_r=H_a(r+1)-H_a(r)$ for $0\le r<68$. The finite check in
Section~\ref{sec:verification} verifies that every child lies in $[0,30]$.
It also verifies that $\sigma(30)_0=30$, $H_a(0)=0$, and $H_a(68)=150+45a$.
The words $\sigma^j(30)$ are nested prefixes. Their limit is a fixed point
$(a_i)_{i\ge0}$ with $a_0=30$. The $n$ full images and the following
$r$-letter prefix give the identity
\begin{equation}\label{eq:seed}
 P(68n+r)=150n+45P(n)+H_{a_n}(r),\qquad 0\le r<68.
\end{equation}
In particular $a_{68n+r}=\sigma(a_n)_r$. The letter itself is the state
of the seed automaton.

\begin{lemma}\label{lem:seed}
The word $(a_i)_{i\ge0}$ avoids additive squares.
\end{lemma}

\begin{proof}
Write $\Delta F=F_0-2F_1+F_2$ for a triple of values. Suppose there is a
triple of equally spaced indices with $\Delta P=0$. Choose one of least
positive step $d$. Reducing~\eqref{eq:seed} modulo 15 leaves just $G_r$.
The finite test in Section~\ref{sec:verification} shows that for
$0\le i,j<68$ with $i\ne j$,
\[
 G_i+G_{(2j-i)\bmod68}-2G_j\not\equiv0\pmod{15}.
\]
The three indices must therefore share one residue $r$ modulo 68. The
parent indices $n$ have step $d/68$, a smaller positive integer. Cancel
constant and affine terms in~\eqref{eq:seed} and divide by 15. This gives
\[
 3\Delta P(n)+\Delta\min(T_r,3a_n)=0.
\]
The cutoff is $0$, $90$, or not divisible by three. At $0$ every term
uses the constant branch. At $90$ every term can use the linear branch,
since $a_n\le30$. Otherwise, any nonempty proper subset of constant
branches contributes a coefficient in $\{-2,-1,1,2\}$ on $T_r$.
That term cannot vanish modulo three. Thus the branches are all constant
or all linear. The first case gives $\Delta P(n)=0$. The second gives
$\Delta(P(n)+a_n)=\Delta P(n+1)=0$. Each case contradicts the least step.
\end{proof}

\subsection{Address groups and the automaton}\label{sec:address}

Take $M=352$. The set $S$ below contains one representative of each
residue modulo 32.
\[
\begin{array}{rrrrrrrr}
 9&11&20&23&25&51&54&59\\
 63&65&112&124&126&131&133&160\\
 162&166&174&175&177&178&202&205\\
 216&245&260&263&264&314&317&332
\end{array}
\]
Use the eleven groups $B_p=S+32p\bmod352$ for $0\le p<11$. Adding $32p$
to one representative gives every address in its residue class modulo 32.
Thus the groups partition the addresses. For $r,u\in S$ with $r\ne u$,
the finite test gives $(2u-r)\bmod352\notin S$. It includes the case
of two equal endpoints modulo 352. Translation preserves this condition,
so~\eqref{eq:address} follows for each $B_p$. With $D=30$ and $L_p=32$,
Lemma~\ref{lem:partition} gives the avoiding coloring with all 22 colors
in every block.

To compute it, start at state $(30,0)$ in $\{0,\ldots,30\}\times\{0,\ldots,351\}$.
At state $(a,r)$ on digit $e$, set
\[
 q=\left\lfloor(68r+e)/352\right\rfloor,\qquad
 (a,r)\longmapsto\bigl(\sigma(a)_q,(68r+e)\bmod352\bigr).
\]
After reading the digits, find $p$ and $\ell$ for the final address $r$ as in
Lemma~\ref{lem:partition}. Output $(p,1)$ for $\ell\le a$, and $(p,0)$ otherwise.
The state after a prefix with value $352n+r$ is $(a_n,r)$. Appending one
digit gives quotient $68n+q$ and the displayed remainder. Since $68r+e<68\cdot352$,
$q$ is a base-68 digit. Thus the transition yields the asserted state
by $a_{68n+q}=\sigma(a_n)_q$. This proves automaticity for the same coloring.

\section{The two-state binary coloring}\label{sec:binary}
\subsection{The substitution and its automaton}\label{sec:binmachine}

Use the length-nine substitution $\mu$ with these two images:
\[
 \mu(0)=\texttt{010001100},\qquad \mu(1)=\texttt{110011101}.
\]
Let $U_a(r)$ count the ones in the first $r$ symbols of $\mu(a)$. Let
$W_z(x)$ count the ones strictly before position $x$ in a binary word $z$.
Since $U_a(9)=3+3a$, the count after $n$ full images and the next prefix is
\begin{equation}\label{eq:bin}
 W_{\mu(z)}(9n+r)=3n+3W_z(n)+U_{z_n}(r),\qquad 0\le r<9.
\end{equation}
At equally spaced positions of one color, the ranks of that color form
a progression exactly when their one-counts form a progression. For color
one they are the same counts. For color zero the ranks are $x-W_z(x)$,
and the positions already form a progression.

\begin{lemma}[Binary signature]\label{lem:signature}
Let $r_j=(i+jt)\bmod9$ for $0\le j<4$, with $0\le i,t<9$.
Choose any four parent bits $x_0,x_1,x_2,x_3$. If all four child bits
$\mu(x_j)_{r_j}$ agree and the four values $U_{x_j}(r_j)$ form an arithmetic
progression modulo three, then $t=0$ and all four parent bits agree.
\end{lemma}

\begin{proof}
For each $i,t$, test all $16$ parent tuples. Keep the tuples with four
equal child bits and three equal successive differences of local counts
modulo three. The numbers kept, summed over $i$, are
\[
\begin{array}{c|rrrrrrrrr}
t&0&1&2&3&4&5&6&7&8\\ \hline
\text{tuples kept}&18&0&0&0&0&0&0&0&0.
\end{array}
\]
The $18$ constant parent tuples at $t=0$ account for all tuples kept.
Section~\ref{sec:verification} gives the finite test.
\end{proof}

\begin{proof}[Proof of the binary assertion of Theorem~\ref{thm:main}]
Consider a double quadruple in $\mu(z)$ with start $x$ and step $d>0$.
Equation~\eqref{eq:bin} modulo three makes the four local counts a
progression modulo three. The child bits are equal. Apply
Lemma~\ref{lem:signature} with $i=x\bmod9$ and $t=d\bmod9$. It gives
$9\mid d$ and equal parent bits. The four parent indices have step $d/9$
and the offset $r$ is common, so the $U$ terms in~\eqref{eq:bin} are equal.
Subtract the common count and the affine term $3n$ and divide by three.
The four parent one-counts then form a progression. The parent bits agree,
so this is a double quadruple in $z$.

Since $\mu(0)$ starts with 0, the iterates $\mu^j(0)$ give nested prefixes
of a fixed point $z=\mu(z)$. A double quadruple of least positive step
would give one at the smaller positive step $d/9$. Thus none exists.
The two-state machine starts at 0, takes $a\mapsto\mu(a)_r$ on digit $r$,
and outputs its state. The identity $z_{9n+r}=\mu(z_n)_r$ proves it computes
this fixed point. Both states occur, for instance at positions 1 and 2.
\end{proof}

Every four consecutive bits contain both colors, since four equal
consecutive bits would be a double quadruple. Both gap sequences thus
take values in $\{1,2,3,4\}$ and avoid additive cubes. Earlier examples
show additive-cube avoidance for a single gap sequence~\cite{CCSS,JR}.
Here the sequences are the gaps of complementary sets.

\section{Verification and scope}\label{sec:verification}

The companion standard-library replay, \texttt{replay/verify.py}, uses the
displayed tables. The seed test evaluates every pair $(a,r)$ for
$0\le a\le30$ and $0\le r<68$, and checks the endpoints and the start state.
It checks the cutoff type at each $r$ and the modular inequality at every
starting residue and nonzero step modulo 68. The address test checks the
transversal and each ordered pair of distinct addresses in every translate.
The binary test checks both full image counts. Its signature loop tests
all $9^2\cdot16$ choices by computing the four child bits and the three
successive differences of their counts modulo three. No finite prefix
test enters either infinite proof.

The Lean 4.34.1 proof uses \texttt{Std}. The file \texttt{DoubleAP.lean}
checks the two explicit avoidance proofs, including their finite tests by
\texttt{decide +kernel}. It uses the representative and translation tests
in place of testing each translated group separately.
The reference \texttt{Challenge.lean} defines occurrence ranks by counting
in the list of all smaller indices. The proof in \texttt{Solution.lean}
matches these ranks to those in \texttt{DoubleAP.lean}. It proves that both
explicit digit machines compute the very colorings in the avoidance proofs.
It also checks that every one of the 22 colors occurs in each aligned block.
The axiom audit for \texttt{Solution.answer} reports only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}. The formal statement is
zero-based. The shift to positive indices, the claims about $w^*$, and
the general partition and cover results are proved in the text.

\paragraph{Research-system disclosure.}
Beyond, a research system operated by Nth Research Collective, helped develop
the constructions, proofs, formalization, and manuscript. The author takes
responsibility for the work. The partition lemma and the binary construction
are the contributions here. The additive-square-free seed construction and
the arrays $G,T$ are due to Chunqing Liu and Chuyu Liu.

\end{document}